\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareUnicodeCharacter{2115}{$\mathbb{N}$}
\DeclareUnicodeCharacter{2124}{$\mathbb{Z}$}
\DeclareUnicodeCharacter{00D7}{$\times$}
\DeclareUnicodeCharacter{2200}{$\forall$}
\DeclareUnicodeCharacter{2211}{$\sum$}
\DeclareUnicodeCharacter{2208}{$\in$}
\DeclareUnicodeCharacter{2227}{$\wedge$}
\DeclareUnicodeCharacter{2228}{$\vee$}
\DeclareUnicodeCharacter{2203}{$\exists$}
\DeclareUnicodeCharacter{2192}{$\to$}
\DeclareUnicodeCharacter{2264}{$\le$}
\DeclareUnicodeCharacter{2260}{$\neq$}
\DeclareUnicodeCharacter{27E8}{$\langle$}
\DeclareUnicodeCharacter{27E9}{$\rangle$}
\DeclareUnicodeCharacter{2223}{$\mid$}
\DeclareUnicodeCharacter{00AC}{$\neg$}
\newcommand{\LeaperAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\REPOSTATUS}{commit \texttt{19f47b2}}

\begin{document}
\title{Counting tours of Beluhov's projection graphs for $\alpha=2$ and $2r<d$}
\hypersetup{pdftitle={Counting tours of Beluhov's projection graphs for alpha=2 and 2r<d},
  pdfauthor={Yufeng Liu}}
\author{Yufeng Liu\\
Hokkaido University\\
ORCID \texttt{0009-0006-8032-7848}}
\date{Version 2, 19 December 2026}
\maketitle

\begin{abstract}
Let $0<a<b<2a$ be integers with $\gcd(a,b)=1$, put $d=b-a$ and
$r=a\bmod d$, and suppose that $\lfloor b/d\rfloor=2$ and $2r<d$, so
that $n=4b-d=7d+4r$. We count the Hamiltonian cycles, as edge sets, of
Beluhov's projection graph $\Pi(a,b,n)$ on $\{0,\ldots,n-1\}$, whose
edges join vertices at distance $a$ or $b$. Beluhov's Conjecture~3
concerns uniqueness for $2r>d$ and even $\lfloor b/d\rfloor$. Here the
Hamiltonian cycles correspond bijectively to the subsets of
$\{0,\ldots,d-2r-1\}$ with no two elements differing by $r$. Writing
$d-2r=qr+t$ with $0\le t<r$, we obtain exactly
$\operatorname{Fib}(q+3)^t\operatorname{Fib}(q+2)^{r-t}$ of them, where
$\operatorname{Fib}(0)=0$ and $\operatorname{Fib}(1)=1$. The proof is
formalized in Lean~4.
\end{abstract}

\section{Introduction}\label{setup:intro}

All intervals in this note are integer intervals, so $[0,n)$ means
$\{0,\ldots,n-1\}$. For coprime positive integers $a<b$, the projection
graph $\Pi(a,b,n)$ of Beluhov~\cite{beluhov} has vertex set $[0,n)$,
two vertices being adjacent when their difference in absolute value is
$a$ or $b$. A \emph{tour} is a Hamiltonian cycle counted as an
undirected edge set: neither a starting vertex nor an orientation is
distinguished.

Beluhov~\cite[Section~10]{beluhov} asked when a particular construction
gives the only tour. We quote his Conjecture~3 (p.~28) as
in~\cite{conj3note}: the glyph $\alpha$, which is lost in the text
extraction of the arXiv version, is restored, and the factor $\alpha$
in the order $2\alpha b-d$ is taken from the construction paragraph on
the same page.
\begin{quote}
Conjecture 3. Suppose that $2a>b$. Let $d=b-a$ and
$\alpha=\lfloor b/d\rfloor$. Suppose, furthermore, that $\alpha$ is
even and that $a\bmod d=b\bmod d>d/2$. Then the projection graph
$(a,b,2\alpha b-d)$ admits a unique tour.
\end{quote}
Version~3 of~\cite{conj3note} proves this conjecture. Here we keep the
order $n=2\alpha b-d$ and the first even quotient $\alpha=2$, and look
at the other side of the threshold $r=d/2$, where $r=a\bmod d$. At the
threshold $d=2r$, the condition $\gcd(d,r)=1$ forces $(d,r)=(2,1)$,
so $(a,b)=(3,5)$, and the graph $\Pi(3,5,18)$ has two
tours~\cite{conj3note}. We exclude this boundary case and assume
$2r<d$.

\begin{theorem}\label{setup:main}
Let $0<a<b<2a$ be integers with $\gcd(a,b)=1$. Put $d=b-a$,
$r=a\bmod d$ and $\alpha=\lfloor b/d\rfloor$, and suppose that
$\alpha=2$ and $2r<d$. Put $T=d-2r$ and write $T=qr+t$ with
$0\le t<r$. Then the tours of $\Pi(a,b,4b-d)$ are in bijection with
the subsets $S\subseteq[0,T)$ that contain no two elements differing
by $r$. For $0\le c<r$ put $L_c=\#\{s\in[0,T):s\equiv c\pmod r\}$.
The number of tours is
\[
 \prod_{c=0}^{r-1}\operatorname{Fib}(L_c+2)
 =\operatorname{Fib}(q+3)^t\operatorname{Fib}(q+2)^{r-t},
\]
where $\operatorname{Fib}(0)=0$, $\operatorname{Fib}(1)=1$ and
$\operatorname{Fib}(j)=\operatorname{Fib}(j-1)+\operatorname{Fib}(j-2)$
for $j\ge2$.
\end{theorem}

\noindent(Lean: \texttt{tourStarts\_injective}, \texttt{sw\_injective},
\texttt{tour\_count\_k1}.)

For $(a,b)=(9,16)$ we have $d=7$, $r=2$ and $T=3=1\cdot2+1$, so
$q=t=1$ and the theorem gives
$\operatorname{Fib}(4)\operatorname{Fib}(3)=3\cdot2=6$ tours; indeed
the only forbidden pair in $[0,3)$ is $\{0,2\}$, which leaves six
subsets. For $(a,b)=(15,28)$ we have $d=13$, $r=2$ and $T=9=4\cdot2+1$;
the residue classes modulo $2$ in $[0,9)$ have sizes $L_0=5$ and
$L_1=4$, giving $\operatorname{Fib}(7)\operatorname{Fib}(6)=13\cdot8=104$
tours.

The proof starts with the degree equations relative to Beluhov's tour
$E$ (Lemma~\ref{setup:table}). We classify the possible defects of a
$2$-factor against $E$ (Sections~\ref{class:sec} and~\ref{class:alt})
and use connectivity to exclude patterns that would close off a proper
subset of the vertices. This encodes each tour by a subset of $[0,T)$
with no two elements at distance $r$ (Section~\ref{pair:upper}). In
the reverse direction we construct a tour from every such subset by
switching edges (Section~\ref{pair:lower}). The Fibonacci factors come
from counting these subsets along the paths formed by the individual
residue classes (Section~\ref{pair:count}). Section~\ref{back:checks}
reports numerical checks, and Section~\ref{back:lean} describes the
Lean formalization. Version~2 clarifies the wording of a few proof
steps after an external language review; the results are unchanged.

\section{Setup}\label{setup:setup}

Since $\alpha=\lfloor b/d\rfloor=2$, we can write $b=2d+r$ with
$0\le r<d$, and then $a=b-d=d+r$. The inequality $b<2a$ becomes
$2d+r<2d+2r$, hence $r>0$; and $\gcd(d,r)=\gcd(b-a,a)=1$. Thus
\[
 a=d+r,\qquad b=2d+r,\qquad n=7d+4r,\qquad
 0<r<d,\qquad \gcd(d,r)=1.
\]
(Lean: \texttt{k1\_param\_eq} for the parameter identities.)
Write $m=d-r$. The degree calculations below need no comparison
between $2r$ and $d$.

For a spanning subgraph $F$ let $x_v(F)$ and $y_v(F)$ be the indicators
of the edges $\{v,v+a\}$ and $\{v,v+b\}$: the value is $1$ if the edge
lies in $F$ and $0$ otherwise (Lean: \texttt{indA}, \texttt{indB}).
An edge with either endpoint outside $[0,n)$ has indicator zero.
A $2$-factor is a spanning subgraph in which every vertex has degree
$2$; thus $F$ is a $2$-factor precisely when
\begin{equation}\label{setup:degree}
 x_{v-a}(F)+y_{v-b}(F)+x_v(F)+y_v(F)=2\qquad(0\le v<n).
\end{equation}

\begin{lemma}[Reference table]\label{setup:table}
For $d>0$ and $0\le r<d$, the following table satisfies
\eqref{setup:degree}. For $r>0$ and $\gcd(d,r)=1$ it gives the
indicators of Beluhov's reference tour $E$.
\[
\begin{array}{c|l|c}
 &v&\mathrm{pat}(v)=(x_v^E,y_v^E)\\ \hline
 R_1 &[0,d+r)&(1,1)\\
 R_2 &[d+r,2d+r)&(0,1)\\
 R_3 &[2d+r,2d+2r)&(0,0)\\
 R_4 &[2d+2r,3d+r)&(0,1)\\
 R_5 &[3d+r,3d+2r)&(1,0)\\
 R_6 &[3d+2r,5d+2r)&(0,1)\\
 R_7 &[5d+2r,5d+3r)&(1,1)\\
 R_8 &[5d+3r,6d+3r)&(1,0)\\
 R_9 &[6d+3r,7d+4r)&(0,0)
\end{array}
\]
Here $R_1,\ldots,R_9$ name the nine rows; for $r=0$ the rows
$R_3,R_5,R_7$ are empty.
\end{lemma}
\begin{proof}
The identification with the tour follows from the edge families in
the section ``Uniqueness for $\alpha=2$'' of~\cite{conj3note}.
For a direct degree check, write $x^E=(x^E_v)$ and $y^E=(y^E_v)$ for
the two coordinates of $\mathrm{pat}(v)$ in the table, extended by zero
outside $[0,n)$, and shift the support of $x^E$ by $a$ and that of
$y^E$ by $b$. The incoming supports are respectively
\begin{align*}
 &[a,2a)\cup[4d+2r,4d+3r)\cup[6d+3r,n),\\
 &[b,2b)\cup[4d+3r,5d+2r)\cup[5d+3r,n).
\end{align*}
Their multiplicities on $R_1,\ldots,R_9$ are
$0,1,2,1,1,1,0,1,2$, complementary to the outgoing sums.
\end{proof}
(Lean: \texttt{k1xE}, \texttt{k1yE}, \texttt{k1tab\_deg'}.)

\subsection{The defect sequence}\label{setup:defects}
For a $2$-factor $F$ put $d_x(v)=x_v(F)-x_v^E$ and
$d_y(v)=y_v(F)-y_v^E$. Extend all sequences by zero at negative indices.

\begin{lemma}[Defect equation and bits]\label{setup:bits}
For $0\le v<n$ we have
\begin{equation}\label{setup:diffeq}
 d_x(v-a)+d_y(v-b)+d_x(v)+d_y(v)=0.
\end{equation}
Define the integer sequence $k$ by $k_v=0$ for $v<0$ and, recursively,
$k_v=d_x(v)-k_{v-b}$ for $v\ge0$, taking the reference indicators to
be zero beyond the table. Then for $0\le v<n$,
\begin{equation}\label{setup:bits-eq}
 x_v(F)=x_v^E+k_v+k_{v-b},\qquad
 y_v(F)=y_v^E-k_v-k_{v-a}.
\end{equation}
In particular the defect sequence determines $F$.
\end{lemma}
\begin{proof}
Subtract \eqref{setup:degree} for the table from the equation for $F$.
The recursion is well defined since $b>0$, and gives the first bit.
Substituting $d_x(u)=k_u+k_{u-b}$ into \eqref{setup:diffeq} gives
$h_v+h_{v-b}=0$ for $h_v=d_y(v)+k_v+k_{v-a}$. Since $h$ vanishes at
negative indices, induction gives $h_v=0$ throughout $[0,n)$.
This proves the second bit. Every edge has a unique smaller endpoint
and length, so the two bits at each vertex recover the entire edge set.
\end{proof}
(Lean: \texttt{defect\_eq'}, \texttt{kk\_exists},
\texttt{bits\_of\_kk'}, \texttt{IsK1Bits}.)

\begin{lemma}[Local rules]\label{setup:local}
At $v\in[0,n)$ put $A=k_{v-a}$ and $B=k_{v-b}$. For $v<n-b$ the
allowed values of $k_v$ from the two bits at $v$ are
\[
\begin{array}{c|c}
 \mathrm{pat}(v)&\text{allowed values}\\ \hline
 (0,1)&\{-B,1-B\}\cap\{-A,1-A\}\\
 (1,0)&\{-1-B,-B\}\cap\{-1-A,-A\}\\
 (1,1)&\{-1-B,-B\}\cap\{-A,1-A\}\\
 (0,0)&\{-B,1-B\}\cap\{-1-A,-A\}.
\end{array}
\]
For $n-b\le v<n$ we have $k_v=-A$; for $n-a\le v<n$ we have in
addition $k_v=-B$, so $A=B$.
\end{lemma}
\begin{proof}
Solving \eqref{setup:bits-eq} with each left side in $\{0,1\}$ gives
$k_v\in\{-B-x_v^E,1-B-x_v^E\}\cap\{y_v^E-A-1,y_v^E-A\}$,
which gives the four rows. From $n-b$ onward both $y$-indicators
vanish, and from $n-a$ onward both $x$-indicators vanish as well.
The corresponding equations give $k_v=-A$ and $k_v=-B$, respectively.
\end{proof}
(Lean: \texttt{local\_interior}, \texttt{local\_truncB},
\texttt{local\_R9}.)

From now on we keep all assumptions of Theorem~\ref{setup:main}:
$0<a<b<2a$, $\gcd(a,b)=1$, $\alpha=2$ and $2r<d$.

\section{Classification of defect sequences}\label{class:sec}

Fix a $2$-factor $F$ with defect sequence $k$ as in Lemma~\ref{setup:bits}.
Write $D=\{0,1\}$ and abbreviate $x_v(F),y_v(F)$ to $x_v,y_v$.
We use the rows $R_1,\ldots,R_9$ of Lemma~\ref{setup:table}. Put
\[
 H=3d+r,\quad L=4d+2r=2b,\quad J=5d+2r,\quad N=a+b=n-L.
\]
On the tail $[L,n)$ the two boundary rules of Lemma~\ref{setup:local}
leave only two possible shapes for $k$.

\begin{lemma}[Tail modes]\label{class:modes}
For $f(i)=k_{L+i}$, $0\le i<N$, we have
\[
 f(i+a)=-f(i)\quad(0\le i<b),\qquad
 f(i+b)=-f(i)\quad(0\le i<a).
\]
Either $f$ vanishes or $d$ is even and $f(i)=(-1)^i f(0)$ throughout.
\end{lemma}
\begin{proof}
On $[n-b,n)=R_8\cup R_9$ we have $y_v=y^E_v=0$, and on
$[n-a,n)=R_9$ we have $x_v=x^E_v=0$. Substituting into
\eqref{setup:bits-eq} gives $k_v=-k_{v-a}$ and $k_v=-k_{v-b}$ there;
these are the boundary rules of Lemma~\ref{setup:local}. Since
$n-b=L+a$ and $n-a=L+b$, they are the two displayed equations.
Addition of $a$ modulo $N$ takes $i$ to $i+a$ if $i<b$ and to
$i-b$ otherwise. In both cases the sign changes, by the first equation
for the forward step and the second read backwards for the wrap.
Thus $f(ja\bmod N)=(-1)^j f(0)$. Since
$\gcd(a,N)=\gcd(a,b)=1$, the first $N$ steps starting
at $j=0$ visit every residue. If $d$ is odd, so is $N=3d+2r$;
returning at $j=N$ gives $f(0)=-f(0)$, hence $f=0$. Otherwise $d$ is
even, so $r$ is odd (as $\gcd(d,r)=1$) and $a=d+r$ is odd. Since $N$
is even, $ja\bmod N$ has the parity of $ja$, which is the parity of
$j$; therefore $f(i)=(-1)^i f(0)$ for all $i$.
\end{proof}
(Lean: \texttt{T2\_tail\_system}, \texttt{T2\_tail\_mode}.)

\begin{lemma}[Tail prefix]\label{class:prefix}
The sequence vanishes on $R_1\cup R_3$, and $k_{L+j}\in D$ for
$0\le j<r$. Consequently a nonzero tail requires $r=1$, $d$ even
and $k_L=1$.
\end{lemma}
\begin{proof}
For $v\in R_1=[0,a)$ both lags $k_{v-a},k_{v-b}$ vanish, so
\eqref{setup:bits-eq} gives $1+k_v,1-k_v\in D$, hence $k_v=0$.
In $R_3$ write $v=b+j$ with $0\le j<r$. The lags are at $j$ and
$v-a=d+j$, both in $R_1$, so $k_v,-k_v\in D$ and $k_v=0$.
Now let $0\le j<r$. Then $L+j\in R_6$, where $x^E=0$, and
$L+j-b=b+j\in R_3$, so $x_{L+j}=k_{L+j}$ lies in $D$.
If the tail is nonzero, Lemma~\ref{class:modes} shows that $d$ is
even and $k_{L+i}=(-1)^ik_L$; then $k_L\in D$ forces $k_L=1$, and
if $r>1$ the entry $k_{L+1}=-1$ contradicts $k_{L+1}\in D$.
\end{proof}
(Lean: \texttt{T2\_R1\_R3\_zero}, \texttt{T2\_tail\_prefix},
\texttt{T2\_tail\_cases}.)

Recall $m=d-r$, so that $a+m=2d$ and $2a+m=H$. For $0\le j<m$ we call
the pair of positions $(a+j,2a+j)$ \emph{slot~$j$}. Call $k$
\emph{clean} if it vanishes on $[0,n)\setminus(P_1\cup P_2)$, where
\[
 P_1=[a,2d),\qquad P_2=[2a,H),
\]
and for each $0\le j<m$ the two entries of slot $j$ satisfy
\[
 (k_{a+j},k_{2a+j})\in\{(0,0),(1,0),(0,1)\}.
\]
(Lean: \texttt{T2Clean}.)

\begin{lemma}[Zero tail]\label{class:clean}
If $k$ vanishes on $[L,n)$, then $k$ is clean. Hence either $k$ is
clean, or $r=1$, $d$ is even and $k_L=1$.
\end{lemma}
\begin{proof}
Suppose $k$ vanishes on $[L,n)$. For $H\le v<L$ we have
\[
 v+a\in[L,J+r)\subset R_6\cup R_7,\qquad
 v+b\in[J,n-a)=R_7\cup R_8,
\]
so $y^E_{v+a}=x^E_{v+b}=1$ and $k_{v+a}=k_{v+b}=0$. By
\eqref{setup:bits-eq}, $y_{v+a}=1-k_v$ and $x_{v+b}=1+k_v$. Since both
lie in $D$, we get $k_v=0$; so $k$ vanishes on $[H,n)$.
For $b\le v<H$ we have $v+b\in[L,J)\subset R_6$, where $x^E=0$ and
$k_{v+b}=0$, so $k_v=x_{v+b}\in D$. This covers $P_2=[2a,H)$; the
rest of $[b,H)$ is $R_3$, where $k$ vanishes by
Lemma~\ref{class:prefix}.

On $R_2=[a,b)$ we have $x^E_v=0$ and the $b$-lag is negative, so
$k_v=x_v\in D$; this covers $P_1$. For $2d\le v<b$ we also have
$v+a\in R_5\subset[H,n)$, so $k_{v+a}=0$ and $y^E_{v+a}=0$, and
$y_{v+a}=-k_v\in D$ together with $k_v\in D$ forces $k_v=0$.
Together with the vanishing on $R_1\cup R_3$ from
Lemma~\ref{class:prefix}, $k$ vanishes outside $P_1\cup P_2$.
Finally $2a+j\in R_4$ for $0\le j<m$, where $y^E=1$, so
$k_{a+j}+k_{2a+j}=1-y_{2a+j}\in D$. Both entries lie in $D$ by the
preceding paragraphs, so the pair $(1,1)$ is excluded.

By Lemmas~\ref{class:modes} and~\ref{class:prefix}, the tail either
vanishes or satisfies $r=1$, $d$ even and $k_L=1$; this gives the
dichotomy.
\end{proof}
(Lean: \texttt{T2\_tail\_pull}, \texttt{T2\_head\_clean},
\texttt{T2\_slot}, \texttt{T2\_clean\_of\_tail},
\texttt{T2\_tail\_cases}, \texttt{T2\_class}.)

\section{The alternating mode}\label{class:alt}

\begin{lemma}[Forced ghost]\label{class:ghost}
Suppose $r=1$, $d$ is even and $k_L=1$. Write $s_v=(-1)^v$ and
$p_v=(1+s_v)/2$. Then $k_v=G(v)$ for $0\le v<n$, where
\[
 G(v)=\begin{cases}
 0&v<a,\\
 p_v&a\le v<H,\\
 s_v&H\le v<n.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Since $d$ is even, $L=4d+2r$ is even, and Lemma~\ref{class:modes}
gives $k_v=s_v$ on the tail. Both steps $a=d+1$ and $b=2d+1$ are odd,
so $s_{v+a}=s_{v+b}=-s_v$. For $H\le v<L$ the positions $v+a$ and $v+b$
lie in the same rows as in the proof of Lemma~\ref{class:clean}, now
with $k_{v+a}=s_{v+a}$ and $k_{v+b}=s_{v+b}$, so
\[
 y_{v+a}=1-k_v+s_v,\qquad x_{v+b}=1+k_v-s_v.
\]
Both lie in $D$, which forces $k_v=s_v$. Next let
$v\in R_2\cup R_4$. The $b$-lag $v-b$ is negative or lies in $R_1$,
where $k$ vanishes by Lemma~\ref{class:prefix}, so $k_v=x_v\in D$.
Also $v+b\in R_6$ with $v+b\ge H$, so $k_{v+b}=s_{v+b}=-s_v$ and
$k_v-s_v=x_{v+b}\in D$. Since $s_v=\pm1$, the two memberships force
$k_v=p_v$. Finally, $k$ vanishes on $R_1\cup R_3$ by
Lemma~\ref{class:prefix}, and so does $G$: it is zero on $R_1=[0,a)$
by definition, and $R_3=\{b\}$ with $b$ odd, so $G(b)=p_b=0$.
\end{proof}
(Lean: \texttt{T2G}, \texttt{T2\_force\_ghost}.)

\begin{lemma}\label{class:exclude}
Under the hypotheses of Lemma~\ref{class:ghost}, $F$ is not a tour.
\end{lemma}
\begin{proof}
Write $i\epsilon$ (a two-digit label, not a product) for the vertex
$c_i+\epsilon$ with $0\le i\le6$ and $\epsilon\in\{0,1\}$, where
\[
 (c_0,\ldots,c_6)=(1,d+2,2d+2,3d+3,4d+4,5d+4,6d+5).
\]
These form a set $C_1$ of fourteen distinct vertices: $d\ge4$ (as $d$
is even and $d>2r=2$), consecutive bases differ by at least $d$, and
$6d+6<n=7d+4$. The pairs lie respectively in
$R_1,R_2,R_4,R_6,R_6,R_8,R_9$, with the two $R_6$ pairs on opposite
sides of $L=4d+2$. Substituting $G$ into \eqref{setup:bits-eq} gives
the following upper endpoints of the edges of $F$ whose lower endpoint
lies in $C_1$ (a dot means that the edge is not in $F$):
\[
\begin{array}{c|ccccccc}
 v&00&10&20&30&40&50&60\\ \hline
 v+a&10&21&30&\cdot&51&60&\cdot\\
 v+b&20&\cdot&\cdot&50&60&\cdot&\cdot\\[3pt]
 v&01&11&21&31&41&51&61\\ \hline
 v+a&11&\cdot&\cdot&41&\cdot&61&\cdot\\
 v+b&21&31&\cdot&\cdot&61&\cdot&\cdot
\end{array}
\]
For instance, at $v\in\{30,31\}$ we have $k_v=s_v$ and both lags
equal $1-p_v$, giving $(x_v,y_v)=(p_v,1-p_v)$; at $v\in\{40,41\}$ the
$a$-lag is $-s_v$ and the $b$-lag is $1-p_v$, giving
$(x_v,y_v)=(p_v,1)$. The table lists fourteen edges, and read without
orientation they form the cycle
\[
 00,10,21,01,11,31,41,61,51,40,60,50,30,20,00.
\]
Every vertex of $C_1$ thus has two incident edges of $F$ inside $C_1$.
Since $F$ is $2$-regular, no edge of $F$ leaves $C_1$, so $C_1$ is a
union of components of $F$. As $C_1$ omits vertex $0$, $F$ is
disconnected and is not a tour.
\end{proof}
(Lean: \texttt{T2\_ghost\_not\_tour}.)

\begin{corollary}\label{class:tour}
Every tour admits a clean defect sequence.
\end{corollary}
\begin{proof}
The degree equations give a defect sequence satisfying the bit
identities. Lemma~\ref{class:exclude} rules out the second alternative
of Lemma~\ref{class:clean}.
\end{proof}
(Lean: \texttt{tour\_clean}.)

\section{Pairing and the upper bound}\label{pair:upper}

Let $F$ be a tour. By Lemma~\ref{setup:bits} its defect sequence is
unique, and by Corollary~\ref{class:tour} it is clean; write
$K(v)=k_v$ for it. Read $K$ as a word on the slots $0\le i<m$: write
$A$ if $K(a+i)=1$, $B$ if $K(2a+i)=1$, and leave the slot blank
otherwise. Cleanliness makes these alternatives disjoint and sets all
other entries of $K$ on $[0,n)$ to zero. We call the word
\emph{paired} if
\begin{equation}\label{pair:eq}
 K(a+j)=K(b+j)\qquad(0\le j<d).
\end{equation}
Since $b+j=2a+(j-r)$, this matches an $A$ at $j$ with a $B$ at $j-r$,
with missing slots read as blanks: for $m\le j<d$ we have
$a+j\in[2d,2d+r)$, outside $P_1$, and for $j<r$ we have $b+j\in R_3$,
so the corresponding entries vanish.

\begin{lemma}\label{pair:square}
Every clean word of a tour is paired.
\end{lemma}
\begin{proof}
For a base $u$, consider the $4$-cycle
\[
 u,\quad u+a,\quad u+a+b,\quad u+b
\]
of $\Pi(a,b,n)$. Write $D(u)=(x_u,y_u,x_{u+b},y_{u+a})$ for the
indicators of its four edges $\{u,u+a\}$, $\{u,u+b\}$, $\{u+b,u+a+b\}$,
$\{u+a,u+a+b\}$ in $F$, and $D_E(u)$ for the same indicators of the
reference tour $E$. Suppose that \eqref{pair:eq} fails at some $j$.
Lemma~\ref{setup:table} and \eqref{setup:bits-eq} then give the
following values:
\[
\begin{array}{c|c|c|c|c}
(K(a+j),K(b+j))&\text{range}&u&D_E(u)&D(u)-D_E(u)\\ \hline
(1,0)&0\le j<d-r&a+b+j&(0,1,1,1)&(1,0,0,0)\\
(0,1)&r\le j<d&j&(1,1,0,1)&(0,0,1,0)
\end{array}
\]
Indeed, in the first row $u,u+a,u+b\ge H$, so $K(u)=K(u+a)=K(u+b)=0$,
and the two lagged terms at $u$ are $K(u-b)=K(a+j)$ and
$K(u-a)=K(b+j)$. In the second row $u=j\in R_1$ (with $u+a=a+j\in R_2$ and
$u+b=b+j\in R_4$), so $K(j)=0$ and both lags at $j$ are negative;
at $u+b$ and $u+a$ the lagged terms are $K(j)=0$, while the unlagged
terms are $K(b+j)=1$ and $K(a+j)=0$. The ranges follow from cleanliness: an $A$ at $j$ needs
$j<m$, and a $B$ at $j-r$ needs $r\le j<d$. All four vertices lie in
$[0,n)$; in the first row the largest is $u+a+b=2a+2b+j<7d+3r<n$.
Thus all four edges of the $4$-cycle lie in $F$. They exhaust the two
edges of $F$ at each of these four distinct vertices, so the four
vertices form a component of $F$. This contradicts connectedness,
since $n>4$.
\end{proof}
(Lean: \texttt{tour\_paired}, using the private lemma
\texttt{noSquare} of \path{Conj3V_Unpaired.lean}.)

Let $\mathcal I(T,r)$ consist of the subsets of $[0,T)$ containing no
pair at distance $r$, and let $\mathcal H$ be the set of tours.
\begin{lemma}\label{pair:starts}
For a tour with clean defect sequence $K$, the set of starts
$S=\{s:0\le s<m,\ K(2a+s)=1\}$ lies in $\mathcal I(T,r)$, and the map
sending a tour to its set of starts is an injection
$\mathcal H\to\mathcal I(T,r)$. In particular
$|\mathcal H|\le |\mathcal I(T,r)|$.
\end{lemma}
\begin{proof}
Let $s\in S$. Since $s<m$ and $r>0$, we have $s+r<d$, and
\eqref{pair:eq} at $j=s+r$ gives $K(a+s+r)=K(b+s+r)=K(2a+s)=1$. Thus
slot $s+r$ carries an $A$, so $s+r<m=d-r$ and $s<T$. If $s+r$ were
also in $S$, slot $s+r$ would carry both an $A$ and a $B$, which
cleanliness excludes. Hence $S\in\mathcal I(T,r)$.

Conversely, $S$ specifies every $B$, and by \eqref{pair:eq} the $A$'s
are exactly at the slots $s+r$ with $s\in S$. Thus equal starts give
equal values of $K$ on $[0,n)$, hence equal right-hand sides of
\eqref{setup:bits-eq} and equal indicators for both lengths at every
lower endpoint in $[0,n)$. These indicators determine the undirected
edge set.
\end{proof}
(Lean: \texttt{T2Starts\_mem}, \texttt{tourStarts\_injective},
\texttt{tour\_count\_k1\_le}.)

\section{The lower bound}\label{pair:lower}

We construct a cyclic list of vertices directly from
$S\in\mathcal I(T,r)$. It consists of $d$ blocks with indices
$j=ir\bmod d$ for $i=0,\ldots,d-1$, in this order. Block $j$ is
\emph{switched} if $j=s+r$ for some $s\in S$, and \emph{ordinary}
otherwise; a switched block has $r\le j<T+r=d-r$, so $j+r<d$. Block $j$
consists of the seven vertices obtained by adding $j$ to the entries of
the corresponding row:
\[
\begin{array}{c|rrrrrrr}
\text{ordinary}&b&0&a&a+b&a+2b&2a+2b&2a+b\\
\text{switched}&a+2b&2a+2b&2a+b&a+b&b&0&a
\end{array}
\]
Both rows use the same seven offsets
$O=\{0,a,b,a+b,2a+b,a+2b,2a+2b\}$. When $j+r\ge d$ (so the block is
ordinary), the four vertices $j+3a+b$, $j+3a$, $j+2a$, $j+r$ are
appended to the block, in this order.

\begin{lemma}\label{pair:list}
For $S\in\mathcal I(T,r)$, the concatenated list, closed back to its
first vertex, is a Hamiltonian cycle of $\Pi(a,b,n)$.
\end{lemma}
\begin{proof}
The signed steps within the two rows are respectively
$(-b,a,b,b,a,-b)$ and $(a,-b,-a,-a,-b,a)$.
If $j+r<d$, the next index is $j+r$. The two blocks cannot both be
switched, since $j-r$ and $j$ would then be two elements of $S$ at
distance $r$. The joining step is $-b$ for two ordinary blocks and $a$
if exactly one of them is switched. If $j+r\ge d$, the steps into and
along the appended part are $(a,-b,-a,-b)$. The next index
$j'=j+r-d$ is below $r$, so block $j'$ is ordinary and starts at
$b+j'$, a step of $b+j'-(j+r)=b-d=a$ from the last appended vertex
$j+r$. In particular, the last index is $j=d-r$, whose appended part
ends at $d$, and the list returns to $b$, the first vertex of block
$0$, by a step of $a$.

Since $\gcd(r,d)=1$, the indices form a permutation of $[0,d)$. Each
offset $h\in O$ occurs exactly once in every block, whether ordinary or
switched, so over all blocks it contributes the vertices $[h,h+d)$.
The appended offsets $h\in\{r,2a,3a,3a+b\}$ occur for the $r$ indices
$j\in[d-r,d)$ and contribute $[h+d-r,h+d)$. In the order
\[
 0,\ r^*,\ a,\ b,\ (2a)^*,\ a+b,\ (3a)^*,\ 2a+b,\ a+2b,\ (3a+b)^*,\ 2a+2b
\]
(stars denote appended offsets), these intervals abut: substituting
$a=d+r$, $b=2d+r$ gives successive left endpoints
\[
 0,d,a,b,3d+r,3d+2r,4d+2r,4d+3r,5d+3r,6d+3r,6d+4r
\]
and final right endpoint $7d+4r=n$. Hence the list has $n$ entries and
visits every vertex of $[0,n)$ exactly once. Every step, including the
closing one, has length $a$ or $b$, so consecutive entries are adjacent
in $\Pi(a,b,n)$, and the list is a Hamiltonian cycle.
\end{proof}
(Lean: \texttt{isTour\_of\_listCycle}, with the private lemmas
\texttt{sw\_cycle}, \texttt{sw\_cover}, \texttt{sw\_len} and
\texttt{sw\_exists} of \path{Conj3V_Switch.lean}.)

\begin{lemma}\label{pair:distinct}
Distinct sets $S\in\mathcal I(T,r)$ give distinct tours. Thus
$|\mathcal I(T,r)|\le |\mathcal H|$.
\end{lemma}
\begin{proof}
For $0\le s<T$ put $j=s+r$ and $C=a+b+j$. The vertex $C$ is the fourth
entry of block $j$. If the block is ordinary, its neighbors on the
cycle are $a+j$ and $a+2b+j$; if it is switched, they are $2a+b+j$
and $b+j$. Consequently the edge $\{C,b+j\}$ lies in the tour exactly
when $s\in S$, whatever the starting vertex or orientation.
\end{proof}
(Lean: \texttt{sw\_injective}, \texttt{tour\_count\_k1\_ge}.)

\section{The count}\label{pair:count}

\begin{lemma}\label{pair:fib}
With the notation of Theorem~\ref{setup:main},
\[
 |\mathcal I(T,r)|=\prod_{c=0}^{r-1}\operatorname{Fib}(L_c+2)
 =\operatorname{Fib}(q+3)^t\operatorname{Fib}(q+2)^{r-t}.
\]
\end{lemma}
\begin{proof}
Two elements of $[0,T)$ at distance $r$ lie in the same residue class
modulo $r$, and within the class $c$ they are consecutive elements
$c,c+r,c+2r,\ldots$. So $\mathcal I(T,r)$ is the set of independent
sets of a disjoint union of $r$ paths, the path for class $c$ having
$L_c$ vertices. Let $P_\ell$ be the number of independent sets of a
path on $\ell$ vertices. Then $P_0=1$ and $P_1=2$, and for $\ell\ge2$
the last vertex is either omitted, leaving $P_{\ell-1}$ choices, or
included, which forces its predecessor to be omitted and leaves
$P_{\ell-2}$ choices. Hence $P_\ell=P_{\ell-1}+P_{\ell-2}$ and
$P_\ell=\operatorname{Fib}(\ell+2)$. The choices multiply across the
classes. Finally $L_c=q+1$ for $c<t$ and $L_c=q$ for $t\le c<r$; an
empty class ($q=0$ and $c\ge t$) contributes $\operatorname{Fib}(2)=1$.
\end{proof}
(Lean: \texttt{indepSets\_path}, \texttt{indepSets\_card},
\texttt{indepSets\_card\_closed}.)

\begin{proof}[Proof of Theorem~\ref{setup:main}]
Lemmas~\ref{pair:starts} and~\ref{pair:distinct} give injections in
both directions between the finite sets $\mathcal H$ and
$\mathcal I(T,r)$, so $|\mathcal H|=|\mathcal I(T,r)|$ and the map of
Lemma~\ref{pair:starts} is a bijection. Lemma~\ref{pair:fib} gives the
claimed formula.
\end{proof}
(Lean: \texttt{k1\_param\_eq}, \texttt{tour\_count\_k1}.)

\section{Computational checks}\label{back:checks}

As a check independent of the proof, we enumerated all $2$-factors of
$\Pi(a,b,n)$ and counted the connected ones. In
Table~\ref{back:counts} the column ``$2$-factors'' counts all
$2$-factors, the column ``Tours'' counts the connected ones, and the
column ``Formula'' evaluates the Fibonacci product of
Theorem~\ref{setup:main}. For example, $(a,b)=(11,20)$ gives $T=5$ and
$r=2$, so the two residue classes have sizes $3$ and $2$, giving
$\operatorname{Fib}(5)\operatorname{Fib}(4)=5\cdot3=15$ tours. The
script \path{verify_count_note.py} (with the enumerator
\path{solver.py}) and its output \path{verify_count_note.out} are
attached to the Zenodo record of this note; the script also checks the
tour counts of the first four rows of the table against an independent
brute-force search for Hamiltonian cycles.

\begin{table}[htbp]
\centering
\caption{Exact counts for $\alpha=2$, $2r<d$ and $3\le d\le9$.}
\label{back:counts}
\begin{tabular}{rrrrrrrr}
\hline
$a$ & $b$ & $d$ & $r$ & $n$ & $2$-factors & Tours & Formula\\
\hline
4&7&3&1&25&9&2&2\\
5&9&4&1&32&28&3&3\\
6&11&5&1&39&81&5&5\\
7&12&5&2&43&27&2&2\\
7&13&6&1&46&244&8&8\\
8&15&7&1&53&729&13&13\\
9&16&7&2&57&243&6&6\\
10&17&7&3&61&81&2&2\\
9&17&8&1&60&2188&21&21\\
11&19&8&3&68&243&4&4\\
10&19&9&1&67&6561&34&34\\
11&20&9&2&71&2187&15&15\\
13&22&9&4&79&243&2&2\\
\hline
\end{tabular}
\end{table}

\paragraph{Other values of $\alpha$.}
Keeping $(d,r)=(3,1)$ and taking $n=2\alpha b-d$, the same enumeration
gives $28$ tours for $(a,b)=(10,13)$ at $\alpha=4$ and $476$ tours for
$(16,19)$ at $\alpha=6$. For odd $\alpha$, the pairs with $\alpha=3$,
$r=1$ and $d=3,4,5,6$ give respectively $18,90,468,2412$ tours. These
are numerical observations only, recorded in the same output file; no
part of the proof uses the enumeration.

\section{Lean formalization}\label{back:lean}

The Lean~4 proof with Mathlib~\cite{lean,mathlib} is available at
\url{https://github.com/wray-lee/oeis-conjectures-lean}, \REPOSTATUS.
It builds on the development of~\cite{conj3note}: the $\alpha=2$
definitions and bit lemmas (\path{Conj3U_Defs.lean},
\path{Conj3U_Bits.lean}, including \texttt{k1\_param\_eq}), the
closed-set lemma \texttt{not\_closed\_of\_tour}
(\path{Leaper_Bridge.lean}) and the list-to-cycle lemma
\texttt{isTour\_of\_listCycle} (\path{Leaper_ListCycle.lean}). The
seven new files in \path{Proofs/} have the following line counts.
\begin{center}
\small
\begin{tabular}{lrp{.51\linewidth}}
\hline
File & Lines & Contribution\\
\hline
\path{Conj3V_Bits.lean} & 264 & Derives the bit rules without assuming $2r>d$.\\
\path{Conj3V_Count.lean} & 186 & Counts independent sets by residue class.\\
\path{Conj3V_Class.lean} & 242 & Classifies defects into clean and exceptional cases.\\
\path{Conj3V_Ghost.lean} & 275 & Excludes the exceptional case for tours.\\
\path{Conj3V_Unpaired.lean} & 207 & Forces pairing by closed four-vertex sets and proves the upper bound.\\
\path{Conj3V_Switch.lean} & 248 & Constructs distinct tours from independent sets for the lower bound.\\
\path{Conj3V_Main.lean} & 27 & Combines the bounds and restores $a,b$.\\
\hline
Total & 1449 &\\
\hline
\end{tabular}
\end{center}

In namespace \texttt{Leaper}, the declaration begins as follows
(\path{Proofs/Conj3V_Main.lean}, proof omitted).
\begin{Verbatim}[fontsize=\scriptsize]
theorem tour_count_k1 (a b : ℕ) (hab : a < b) (hb2 : b < 2 * a)
    (hcop : Nat.Coprime a b) (h2 : b / (b - a) = 2)
    (hr : 2 * (a % (b - a)) < b - a) :
    {E : Finset (Sym2 (Fin (2 * (b / (b - a)) * b - (b - a)))) |
        IsTour (piGraph a b (2 * (b / (b - a)) * b - (b - a))) E}.ncard
      = Nat.fib ((b - a - 2 * (a % (b - a))) / (a % (b - a)) + 3)
          ^ ((b - a - 2 * (a % (b - a))) % (a % (b - a)))
        * Nat.fib ((b - a - 2 * (a % (b - a))) / (a % (b - a)) + 2)
          ^ (a % (b - a) - (b - a - 2 * (a % (b - a))) % (a % (b - a))) := by
\end{Verbatim}

We built the modules one at a time in dependency order in a clean
checkout. The check file \path{Proofs/Check/Conj3V_Main.lean}, which is
part of the commit, imports the last module and runs
\begin{Verbatim}[fontsize=\small]
#print axioms Leaper.tour_count_k1
\end{Verbatim}
The kernel-checked theorem depends only on \LeaperAxioms.
None of the seven modules uses \verb|native_decide|.

Three declarations set \verb|maxHeartbeats| locally:
\begin{center}\small
\begin{tabular}{llr}
File & Declaration & Limit\\ \hline
\path{Conj3V_Ghost.lean} & \verb|T2_force_ghost| & 1,200,000\\
\path{Conj3V_Ghost.lean} & \verb|T2_ghost_not_tour| & 4,000,000\\
\path{Conj3V_Unpaired.lean} & \verb|tour_paired| & 1,000,000
\end{tabular}
\end{center}

\section*{Acknowledgments}
This note and the accompanying Lean formalization were prepared with
the assistance of Claude (Anthropic), an AI system, under the
author's direction.
The author is Yufeng Liu (Hokkaido University, ORCID
\texttt{0009-0006-8032-7848}).

\end{document}